\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.05in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath,graphicx,booktabs,microtype,xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163952}
\definecolor{teal}{HTML}{00675B}
\definecolor{rust}{HTML}{983D21}
\hypersetup{pdftitle={Prime spectra of nonlinear index codes at rate three},pdfauthor={Joshua Nunley},
colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\Z}{\mathbb Z}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
\title{Prime spectra of nonlinear index codes at rate three}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
A broadcast of three symbols per message symbol can be optimal in the
limit without being optimal at any finite block length. We show that the
prime alphabets on which equality occurs can form any computably
enumerable set. One directed single-unicast instance works for all
alphabets, with arbitrary encoding and decoding. Over every integer base
and at every block length the penalty for missing equality is exactly
one symbol. Each receiver can lack at most three other messages, with
each message missing at most four times.

We can prescribe a full progression of successful widths at each
admitted prime, with step determined by the first halting time.
On a different instance the first successful width is three at every
prime, yet the set of primes succeeding at all sufficiently large widths
is undecidable for a suitable choice of the input. We characterize which eventual periods are compatible
with any prescribed positive first width. The same graphs work
for unrestricted codes and linear encoders over prime fields. Every
eventual pattern obtained here also occurs for an undirected graph in
which each receiver lacks at most four other messages. On such graphs we also
determine which sets of field characteristics, zero included, can be
exactly those over which linear codes attain rate three.

Ganz obtained the unrestricted threshold result at rate four and the linear
result at rate three. We adapt his matrix simulation and compare
two pairs of inputs incident to a common site.
Six applications identify the binary operations forced by decoding,
while leaving enough freedom to build the code at the original width.
\end{abstract}

\section{Which alphabets attain the rate?}

A sender knows a word for every vertex of a finite directed graph $G$.
Receiver $i$ wants word $i$ and knows the words at the out-neighbors of
$i$. A single broadcast must allow every receiver to recover its word
on every input. An \emph{interferer} at $i$ is a different vertex whose
word is unknown to $i$. All functions are allowed.

Give each word $t$ letters in base $b$, where $b\ge2$ and $t\ge1$ are
integers. Write $\ell_b(G,t)$ for the least broadcast length in letters
of this base. Equivalently, messages take $q=b^t$ values each and a
length $h$ allows up to $b^h$ broadcast values. The broadcast rate is
$\inf_{t\ge1}\ell_b(G,t)/t$. At rate three the \emph{prime spectrum} is
\[
       \{p\text{ prime}:\ \ell_p(G,t)=3t\text{ for some }t\ge1\}.
\]
It is computably enumerable. At every fixed prime and width the
existence of a code can be checked by a finite search. Run the searches
in order of increasing $p+t$.

\begin{theorem}\label{th:main}
From a program enumerating any set $S$ of primes one can effectively
construct a directed single-unicast instance $G$ with largest induced
acyclic set of size three and prime spectrum $S$. There are thresholds
$d_p\in\{3,4,\ldots\}\cup\{\infty\}$, finite exactly for $p\in S$,
such that simultaneously for every $b,t$,
\begin{equation}\label{eq:answer}
 \ell_b(G,t)=
 \begin{cases}
  3t & \text{if } t v_p(b)\ge d_p \text{ for all primes } p\mid b,\\
  3t+1 & \text{otherwise}.
 \end{cases}
\end{equation}
Here $v_p$ is the prime exponent. One can require at most three
interferers per receiver and at most four occurrences of each message
as an interferer.
\end{theorem}

For example, in base $12$ the two tests are $2t\ge d_2$ and $t\ge d_3$.
A missing prime rules out every width. Even then the rate is three.
Taking an enumerable undecidable set gives a single finite graph for
which no algorithm decides finite attainment as a function of the
prime. The conclusion concerns integer broadcast length. In the second
case we do not determine the minimum number of distinct broadcast values
between $b^{3t}$ and $b^{3t+1}$.

\subsection*{First success, gaps and eventual success}

Call a width \emph{successful} when length $3t$ suffices. A first
success need not start a run of consecutive successes.
Write $\mathbb N=\{0,1,\ldots\}$. In the next result the zero member
of each set is included for addition only.

\begin{theorem}\label{th:progressions}
From the same input as in Theorem~\ref{th:main} one can effectively
construct two further graphs $G_1,G_2$ with the same acyclic size,
interference bounds and limiting rate. Use the program of
Section~\ref{sec:program}, whose first halting time $T(p)$ exists
precisely at $p\in S$ and then satisfies $T(p)\ge p$. Put
\[
 w_p=\begin{cases}4^{T(p)+1}& p\in S,\\ 0& p\notin S,\end{cases}
 \qquad W_1(p)=w_p\mathbb N,\qquad
 W_2(p)=3\mathbb N+w_p\mathbb N.
\]
For $i=1,2$ and all $b,t$ we have
\[
 \ell_b(G_i,t)=
 \begin{cases}
 3t & t v_p(b)\in W_i(p)\ \text{for every prime }p\mid b,\\
 3t+1 & \text{otherwise}.
 \end{cases}
\]
At prime bases these minima are unchanged if we require the encoder
to be linear over the prime field.
\end{theorem}

For $G_1$ an admitted prime has first success $w_p$ and the gap
to each next success is also $w_p$. For $G_2$ every prime has first
success three. Indeed width three works at every base. At a prime in
$S$ the last failure is $2w_p-3$. At a prime outside $S$ exactly the
positive multiples of three work. We prove these assertions in
Section~\ref{sec:progressions}.

In particular a fixed graph can have first success three at every
prime and an undecidable least eventual period. Here the period is
the least positive shift preserving the success indicator beyond some
width. It is one on $S$ and three elsewhere for $G_2$. For an
undecidable $S$, every total computable bound $B(p)$ is exceeded at
arbitrarily large $p\in S$ both by the gap for $G_1$ and by the last
failure for $G_2$.

\lead{Which eventual patterns are possible?}
The preceding example has only two eventual periods. More generally,
say the \emph{eventual divisor} at $p$ is $D(p)$ if for all sufficiently
large $t$ success is equivalent to $D(p)\mid t$. We use $D(p)=0$
for no positive success. This differs from the least positive shift
of an empty tail, which is one. Section~\ref{sec:profiles} proves
existence and uniqueness for any graph, using success to mean that
a broadcast with at most $p^{3t}$ values exists.

\begin{theorem}\label{th:first}
Fix an integer $a\ge1$ and a function $D$ from the primes to
$\mathbb N$. A finite graph can have first successful width $a$
at every prime and eventual divisors $D$ if and only if
\begin{enumerate}
\item $D(p)\mid a$ for all primes $p$, and
\item for each integer $j>0$ the primes $p$ with $D(p)\mid j$
      form a computably enumerable set.
\end{enumerate}
The criterion is the same for linear encoders over the prime fields.
One graph realizes both conclusions simultaneously, with the acyclic
size and interference bounds of Theorem~\ref{th:main}. At every width
over a prime field the two minimum lengths agree. Over any integer base the rate
is three, width $a$ succeeds, and every failed width costs exactly
one extra symbol.
\end{theorem}

For example, let $a=6$ and use $D(p)=2$ on an enumerable undecidable
set $S$ and $D(p)=6$ elsewhere. The test set is empty for odd $j$,
all primes for multiples of six, and $S$ otherwise. Thus every prime
starts at six but the eventual pattern can distinguish $S$.
At the composite base $p^6$ width one necessarily succeeds.
The first-width requirement is only at prime bases.

\lead{Undirected graphs.}
Call a graph \emph{undirected} if receiver $i$ knows word $j$ exactly
when receiver $j$ knows word $i$. In such a graph an induced acyclic set
is a set of vertices no two of which know each other's words. The
eventual patterns above do not need directed side information.

\begin{theorem}\label{th:undirected}
From each graph $G$ constructed for
Theorems~\ref{th:main}--\ref{th:first} one can effectively construct an
undirected graph $R$ of rate three with largest induced acyclic set of
size three and at most four interferers per receiver, such that $R$ and
$G$ have the same eventual divisor at every prime. The same divisors
describe linear encoders over the prime fields. In particular every
computably enumerable set of primes is the prime spectrum of an
undirected graph of rate three.
\end{theorem}

The proof in Section~\ref{sec:undirected} combines the symmetrization
of \cite{Threshold} with the uniqueness of the eventual divisor. It does
not preserve the first successful width.

\lead{Which characteristics are possible?}
Linear encoders make sense over any field $K$, with words in $K^t$. The
receivers may use arbitrary functions, although Section~\ref{sec:characteristics}
shows that linear ones suffice. Characteristic zero is now a further case.

\begin{theorem}\label{th:characteristics}
Let $C$ consist of primes and possibly zero. The following are
equivalent.
\begin{enumerate}
\item There is a finite graph such that for every field $K$ some width
      $t$ has a $K$-linear code of length $3t$ if and only if the
      characteristic of $K$ is in $C$.
\item The primes in $C$ form a computably enumerable set, and if $0\in C$
      then all but finitely many primes are in $C$.
\end{enumerate}
In this case one can take an undirected graph with at most four
interferers per receiver, with rate three for arbitrary codes and for
linear codes over every field. On this graph base $b$ admits a code of
length $3t$ at some width $t$ if and only if every prime divisor of $b$
is in $C$.
\end{theorem}

For scalar linear network codes Dougherty, Freiling and Zeger \cite{DFZ}
realize solvability over each field of any given system of polynomial
equations with integer coefficients. The characteristics that occur for
one such system are a finite set of primes, or zero and all but finitely
many primes. The larger class in Theorem~\ref{th:characteristics} comes
from allowing every width.

\lead{Why three?}
A set of vertices inducing no directed cycle gives a lower bound on
rate \cite{BY}. With the other messages fixed, one can decode this set
in reverse topological order. At rate two there is a stronger
restriction. The alignment criterion of Blasiak, Kleinberg and Lubetzky
\cite[Theorem~3.9]{BKL} and Maleki, Cadambe and Jafar
\cite[Corollary~1 and Theorem~4]{MCJ} gives a two-symbol code over
every sufficiently large field when the broadcast rate is two.
Taking a finite extension of each prime field gives finite attainment
at every prime. If using the binary formulation of the criterion, the
limiting cost is independent of the base. Indeed, concatenate $N$
copies of any code, inject words of the new base into the input
alphabets and pack the output into the new base. Rounding the input
length down and the output length up costs less than one letter on
each side, and $N$ can tend to infinity.

For the finite case the alignment obstruction has a short proof.
Suppose some alphabet of size $q>1$ permits $q^2$ broadcast values.
At a fixed assignment, color vertex $j$ by the set of values obtained
by varying its letter alone. If $j$ interferes at $i$, varying $i,j$
together gives a bijection onto the broadcasts since one decodes $i$
then $j$. The two colors differ. If $k$ also interferes at $i$,
represent any broadcast obtained by changing $k$ alone by changes of
$i,j$. Decoding $i$ shows that its letter did not change. Hence the
color of $k$ is contained in that of $j$, and conversely. Assign
distinct field elements $x$ to the colors and columns $(1,x)^\top$
to the vertices. Each receiver can cancel all known terms, and
its interferers now occupy at most one direction distinct from its
own. Thus attainment at two outputs for one alphabet gives a
two-output code over every sufficiently large extension field.

\lead{The closest results.}
Ganz \cite[Theorems~1.1 and 1.4]{Ganz} gives the threshold formula at
four for arbitrary codes and at three under a linearity restriction.
Section~19.2 of that paper asks whether three suffices with unrestricted
receivers. Linear impossibility does not by itself settle this question.
Nonlinear index codes can improve on the linear optimum \cite{LS}.
The fixed-broadcast method is related to the network coding
correspondence \cite{ESL}. For the broader undecidability problem
in network coding see Li \cite{Li}.

Ganz \cite[Theorem~16.1 and Corollary~16.3]{Ganz} also realizes
additive sets of widths in directed index coding, including separate
choices at finitely many primes and a default choice. Section~17 of
that work treats powers of two with small graphs, and Section~19.3 asks
which relations between primes and widths can occur. Our question in
Theorem~\ref{th:progressions} is how the widths can vary over
infinitely many primes for a single graph at rate three.
Theorem~\ref{th:first} answers the corresponding question for eventual
divisors when all primes have the same first width. We make no
claim of an efficient representation of a given large step.

With only three outputs we retain the sum and triangle tests and the
strategy of extracting an abelian group from one broadcast value in
\cite[Sections~3--7]{Ganz}, with a change in how the group laws are
identified. In the four-output construction a fourth site can support
a change of inputs without interfering with the two being compared.
We use the edge opposite the common site instead. A single comparison
reverses the arguments. Six comparisons restore their order and permit
a matrix correction. The use of three other unknown messages is sharp
for a proper spectrum, as shown in Section~\ref{sec:sparse}.

\subsection{The matrix problem}

A system $P$ has finitely many wires, one required to be the identity.
Its equations are $C=A+B$ or $C=BA$ on named wires, with composition
acting first by $A$. Write $D_p(P)$ for the positive integers $d$ at
which these equations have a solution in $d\times d$ matrices over
$\Fp$. Polynomial equations in noncommuting variables fit this format.
Use $Z+Z=Z$ to define zero, $A+Z=B$ for equality, and an equation
$A+B=Z$ for negation.

\begin{theorem}[Transfer]\label{th:transfer}
For every such $P$ there is an effective graph $G_P$ with three output
messages and linearly many messages in the number of wires and equations.
It has rate three in every base. Its prime spectrum is
$\{p:D_p(P)\ne\varnothing\}$. For $q=b^t$ the following hold.
\begin{enumerate}
\item If a broadcast uses at most $q^3$ values, then
      $v_p(q)\in D_p(P)$ for every $p\mid q$.
\item If all these dimensions belong to the indicated sets and are
      at least three, then $q^3$ values suffice.
\item In all cases $q^3\prod_{p\mid q}p$ values suffice.
\end{enumerate}
\end{theorem}

We give a proof of the spectrum and rate assertions independent of the
matrix commutator theorem used for the precise lengths. The graph is
the same in both arguments. The degree bounds of Theorem~\ref{th:main}
will follow by a further transformation.

\begin{proof}[Deduction of Theorem~\ref{th:main}]
Section~\ref{sec:program} constructs a finite system $P$ with
$D_p(P)\ne\varnothing$ precisely for $p\in S$. The construction
adapts the simulation in \cite[Sections~9--10]{Ganz}. Our padding
step in Lemma~\ref{lem:tails} turns $P$ into a system $P^+$ with
\[
        D_p(P^+)=\{d\ge1:d\ge 3\min D_p(P)\},
        \qquad \min\varnothing=\infty.
\]
Thus $d_p=3\min D_p(P)$ is a threshold for $P^+$, and every
successful dimension is at least three.

Apply Theorem~\ref{th:transfer} to $P^+$ and then use the transformation of
Section~\ref{sec:sparse}. The product of distinct primes dividing $q$
is at most $b$. Thus if length $3t$ is impossible, length $3t+1$
suffices. Three outputs already force length at least $3t$ before
the transformation. Afterwards there is still an acyclic triple, and
four acyclic vertices would require $4t$ letters, impossible for $t>1$.
\end{proof}

\section{Comparing inputs with only three sites}\label{sec:compare}

We first construct a graph $H(P)$ for a system $P$.
Later we put $G_P=H(\widehat P)$ for a slight enlargement preserving
all exact dimensions. We describe the receivers and the consequences
of using exactly $q^3$ broadcast values together. The graph itself
does not depend on $q$.

\lead{Messages.}
Three messages $O_1,O_2,O_3$ are called outputs, with sites $1,2,3$.
All other messages are inputs. There are ordinary inputs, each incident
to two or three sites, and tests. Each test is a fresh input specified
by a list $D$ of ordinary inputs and a set $J$ of sites. Each message
has its own receiver.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Demand&Known inputs&Known outputs\\
\midrule
$O_i$&All tests, plus ordinary inputs incident to $i$&None\\
Ordinary input&All other inputs&One designated incident output\\
Test $(D,J)$&All other inputs except $D$&Outputs in $J$\\
\bottomrule
\end{tabular}
\end{center}

An edge is an ordinary input incident to two sites with its tail
designated. A \emph{unit edge} includes a private parallel copy with
the head designated instead, and one test listing both and observing
both endpoints. Only the original enters subsequent tests.

\lead{At equality.}
With the inputs fixed the broadcast is injective in the three outputs.
At the bound $q^3$ it is bijective. Fix one broadcast value throughout.
Every tuple of inputs now specifies exactly one output tuple
$(f_1,f_2,f_3)$. Changing an ordinary input can affect only its incident
sites, by decoding at the other outputs. Varying it alone permutes
its designated output, in every context, by decoding at that input.

Fix the inputs outside a test and its list. For the $q$ letters of the
test, the sets of observed tuples obtained by varying the list are
pairwise disjoint. If each has size at least $q^{|J|-1}$, all have
that size. We use this elementary count repeatedly.
\begin{itemize}
\item The test for a unit edge gives exactly $q$ pairs, with both
projections surjective by the two designations. The pairs form the
graph of a bijection. Hence the main edge alone permutes both outputs.
A test of this main edge together with one more input, observing its
two endpoints, also gives the graph of a bijection.
\item A triangle test lists one unit edge per side and observes
all sites. Each pair of outputs ranges over all $q^2$ values. Fix the
edge joining the pair and vary the other two independently. Thus the
test gives exactly $q^2$ triples, with any two outputs determining the
third. For a fixed value at one site, the pairs at the other sites form
a set of size $q$, disjoint from those for any different value. Holding
the two incident edges fixed and varying the opposite edge exhausts
that set.
\end{itemize}

Fix base letters for all inputs including tests, and call each base
output $0$. At a site $i$ the unary coordinate of an incident unit edge
is its output there on varying that edge alone. It identifies the edge
alphabet with the site alphabet, taking the base letter to $0$.
At the other endpoint the identification may be different.

\subsection{A comparison that reverses its arguments}

At site $i$ order the other sites $j,k$. Take unit edges $X,C$ on
$ij$ and $Y,D$ on $ik$. Write $F_{X,Y}(x,y)$ for the output at $i$
on varying just $X,Y$ in their site-$i$ coordinates. It is bijective
in each argument separately and $0$ is a two-sided identity.
Add a unit edge $Z$ on $jk$ and an ordinary input $W$ incident to all
three sites and read at $i$. Use the four tests in Figure~\ref{fig:move}.

\begin{figure}[ht]
\centering
\begin{minipage}{.43\linewidth}
\centering
\begin{tikzpicture}[scale=.95,thick,
 site/.style={circle,fill=ink,text=white,inner sep=3pt,minimum width=18pt}]
\node[site] (i) at (0,2.35) {$i$};
\node[site] (j) at (-1.7,0) {$j$};
\node[site] (k) at (1.7,0) {$k$};
\draw[teal] (i) to[bend right=21] node[left] {$X$} (j);
\draw[rust] (i) to[bend left=10] node[right,pos=.58] {$C$} (j);
\draw[teal] (i) to[bend left=21] node[right] {$Y$} (k);
\draw[rust] (i) to[bend right=10] node[left,pos=.58] {$D$} (k);
\draw[ink] (j) -- node[below] {$Z$} (k);
\node[draw=ink,fill=white,circle,inner sep=2pt] (w) at (0,.62) {$W$};
\draw[ink,dashed,thin] (i)--(w)--(j) (w)--(k);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.54\linewidth}
\centering
\begin{tabular}{@{}lll@{}}
\toprule
&Hidden list&Sites observed\\
\midrule
1&$C,Y,Z$&$i,j,k$\\
2&$W,X$&$i,j$\\
3&$W,D$&$i,k$\\
4&$W,Z$&$j,k$\\
\bottomrule
\end{tabular}
\end{minipage}
\caption{One comparison. $W$ reaches all sites. The opposite edge
$Z$ keeps a set of pairs unchanged while $W$ varies. Private copies
and their tests are omitted.}\label{fig:move}
\end{figure}

\begin{lemma}\label{lem:swap}
In every extremal fiber, $F_{X,Y}(x,y)=F_{C,D}(y,x)$.
\end{lemma}
\begin{proof}
Use the unary coordinate at $i$ also for $W$. By test 2, $W(x)$
alone and $X(x)$ alone agree at $j$, since they agree at $i$.
Adding $Y(y)$ to both settings preserves agreement at $j$ by
nonincidence. Use test 2 backwards in this new context to recover
agreement at $i$. Thus the left side is also the value with $W(x),Y(y)$.
By test 3 the right side is the value with $C(y),W(x)$.

For fixed $C,Y$ consider the pairs at $j,k$ obtained by varying $Z$.
This set is independent of $W$. Indeed test 4 allows just $q$ pairs
over both variables, and varying $Z$ alone exhausts $q$ pairs for
every $W$. For fixed $W$, test 1 says that two choices of $C,Y$
agree at $i$ exactly when these sets coincide. Thus agreement at $i$
persists as $W$ changes. Apply this to $C(y)$ alone and $Y(y)$ alone,
which agree with $W$ at base, and change $W$ to $W(x)$.
\end{proof}

\subsection{Six comparisons and a matrix correction}\label{sec:six}

For each site choose a reference pair, one unit edge on each incident
side. To identify a desired pair with that pair, join them by a sequence
of six comparisons. Use five fresh intermediate pairs, and fresh $W,Z$
at each step. The lemma six times gives literal equality with the
reference operation in the original argument order.

Why six? To construct a code on a finite abelian group, an edge of
slope $a$ from $i$ to $j$ will contribute $(x,-ax)$ on those sites.
A unit slope is an automorphism. Looking from the other end then replaces
$a$ by $a^{-1}$ after reparametrizing the input. In Figure~\ref{fig:move}
let $a,b$ be the slopes of $X,Y$ viewed from $i$. Give $C$ any unit
slope $c$, give $Z$ slope $bc^{-1}$ from $j$ to $k$, and give $W$
contributions
\[
               (x,-ax,bc^{-1}ax).
\]
For test 1, contributions $(u,v,w)$ obey
$w+bu+bc^{-1}v=0$. For tests 2 and 4 the two projected contributions
lie on the same graph. For test 3 the same holds when $D$ has slope
$-bc^{-1}a$. A discrepancy affects only that test of the four.

Thus a step with no discrepancy takes
$(a,b)$ to $(c,-bc^{-1}a)$. Two steps choosing $c,d$ take it to
$(d,bc^{-1}ad^{-1}c)$. For three successive pairs of choices use
$(I,I),(I,E),(F,I)$. After two, four and six steps one obtains
\begin{equation}\label{eq:comm}
       (I,ba),\qquad (E,baE^{-1}),\qquad
       (I,baE^{-1}F^{-1}EF).
\end{equation}
We must end at the actual reference pair $(I,I)$. Thus the only
possible discrepancy is the image of $I-baE^{-1}F^{-1}EF$ in test 3
of the last step. The graph specifies no matrices. Each sequence can
choose its own $E,F$ when constructing the code.

\lead{A second choice within the same six comparisons.}
Write $[E,F]=E^{-1}F^{-1}EF$. We can also realize a product of
two such terms. Take successive left slopes
\[
        (L_0,\ldots,L_6)=(a,\ I,\ E,\ F,\ FGF^{-1},\ FH,\ I).
\]
Here $G,H$ denote two more automorphisms. Starting at $R_0=b$, the
recurrence $R_{j+1}=-R_jL_{j+1}^{-1}L_j$ gives
$R_6=ba[E,F][G,H]$ by cancellation. Prescribe $I$ instead as the
last right slope. The only possible discrepancy is now
$I-ba[E,F][G,H]$ at the same test. This is the choice used in
the formal verification.

\section{Recovering equations from decoding}\label{sec:recover}

\subsection{Unit triangles}

Create a reference triangle and give each unit label a unit edge on
each of $12,23,13$. The distinguished label $I$ uses the reference
edges. Add triangle tests on $(I,I,I)$, on $(A,I,A)$ and $(I,A,A)$
for every unit label $A$, and on $(A,B,C)$ for each requested unit
product $BA=C$. Triples are in the side order $12,23,13$.
At every site of every such triangle synchronize its incident pair
with the reference pair by Section~\ref{sec:six}. The local orders
are $(12,13),(12,23),(13,23)$ at $1,2,3$. The auxiliary triangles
internal to comparisons need no further synchronization.

Call the reference operations $\cdot,\circ,*$ in site order. On the
reference edges let $a,b,c$ carry unary coordinates from $1$ to $2$,
$1$ to $3$, and $2$ to $3$, respectively. These are bijections
preserving the respective identities. Vary the reference triangle
with letters $x,z,y$ at the tails of $12,13,23$. Its outputs are
\[
                   x\cdot z,\qquad a(x)\circ y,\qquad b(z)*c(y).
\]
Replace the three letters by $0,x\cdot z,a(x)\circ y$. The first
two outputs agree, so the third agrees as well. Hence
\begin{equation}\label{eq:group}
              b(z)*c(y)=b(x\cdot z)*c(a(x)\circ y).
\end{equation}

\begin{lemma}\label{lem:laws}
The reference operations are group operations. The maps $a,c$
are isomorphisms and $b$ is the composition $ca$ followed by inversion.
\end{lemma}
\begin{proof}
Let $L_u(v)=u*v$. Setting $z=0$ gives
$L_{b(x)}c(a(x)\circ y)=c(y)$. Since $c$ is onto,
\eqref{eq:group} implies
\[
       L_{b(x\cdot z)}=L_{b(z)}L_{b(x)},\qquad
       b(x\cdot z)=b(z)*b(x),
\]
where the second equality follows by evaluation at zero. Since $b$
is onto, $L_{u*v}=L_uL_v$. This is associativity. The identity
and separate bijectivity now give a group, and $b$ identifies
the first operation with the opposite group. Setting $y=0$ as well
gives $c(a(x))=b(x)^{-1}$. The formula at $z=0$ then shows
$c(u\circ y)=c(u)*c(y)$ for every $u,y$, using surjectivity of $a$.
These facts give the claims about $a,c$.
\end{proof}

Identify the groups via $a,c$ and use multiplicative notation.
For a tested unit triangle denote its unary contributions by
$(x,A(x))$, $(y,B(y))$ and $(z,C(z)^{-1})$. We have not assumed
that these maps are homomorphisms. All three reference labels now
give the identity map. The synchronized operations give the outputs
\[
                     xz,\qquad A(x)y,\qquad C(z)^{-1} B(y).
\]
Repeating the comparison that gave \eqref{eq:group} yields
\[
                    C(z)^{-1} B(y)=C(xz)^{-1} B(A(x)y).
\]
Take $y,z$ equal to the group identity to obtain $C=BA$. Taking
just $y$ equal to the identity then gives $C(xz)=C(x)C(z)$.
The triangles with an identity side ensure that each label gives
the same automorphism on all sides. The remaining triangles enforce
precisely the required products in the sense that each required
product now holds.

\subsection{Sums with an invertible result}

To require $A+B=C$, use an edge on $12$ for $A$, one on $13$ for
$B$ and a unit edge on $13$ for $C$. Either operand can instead use
an ordinary edge, read at $1$, without doubling. Its unary head map
need not be bijective. Keep the same convention of inversion on $13$.
Add a three-site input $H$ read at $1$ and the following tests.
\[
\begin{array}{c|ccc}
\text{list}&H,A&H,B&H,C,I_{23}\\
\hline
\text{sites}&1,2&1,3&1,2,3
\end{array}
\]
In each of the first two tests the first output determines the pair,
since $H$ alone permutes the first output. Comparing letters with the
same first output fixes the unary triple of $H$ as
$(x,A(x),B(x)^{-1})$. In the third test $C,I_{23}$ alone realize
all pairs on the first two sites for each fixed $H$. Counting again
shows the first two outputs determine the third. Compare $H(x)$
alone to $C(x)$ and $I_{23}(A(x))$ together. Their third outputs
give $B(x)^{-1}=C(x)^{-1}A(x)$, or
\begin{equation}\label{eq:add}
                          C(x)=A(x)B(x).
\end{equation}
At site 3 the needed pair was already synchronized on the triangle
$(C,I,C)$.

Always require $I+V=U$ for two unit labels. Thus $U(x)=xV(x)$.
Computing $U(xy)$ in two ways and cancelling gives $yV(x)=V(x)y$.
Surjectivity of $V$ forces commutativity. Switch to additive notation.
Equation~\eqref{eq:add} is now a pointwise sum, including for the
ordinary operands.

\subsection{Compiling the wire list}

Represent every wire $A$ by $U_A-V_A$, using two unit labels.
Use the preceding $I+V=U$ for the wire prescribed to equal identity.
For every gate $C=A+B$ or $C=BA$, form two lists of three unit
labels. Their sums must agree.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Gate&Positive list&Negative list\\
\midrule
$C=A+B$&$U_A,U_B,V_C$&$V_A,V_B,U_C$\\
$C=BA$&$U_B U_A,V_B V_A,V_C$&$U_B V_A,V_B U_A,U_C$\\
\bottomrule
\end{tabular}
\end{center}
Give the four products their own unit labels and product triangles.
For a uniform convention one can include those same four products
even at an addition gate, where they are unused.

For lists $(P_j),(Q_j)$ indexed cyclically by $j=1,2,3$, introduce
fresh ordinary edges $L_j$ on $12$ and $R_j$ on $13$. Impose
\begin{equation}\label{eq:cycle}
                 L_j+R_j=P_j,\qquad L_{j+1}+R_j=Q_j.
\end{equation}
All six results are invertible. Summing pointwise cancels the
auxiliary functions, so the original gate equation holds. There is
no assumption that a partial sum is invertible or that the auxiliary
functions are additive. This completes the definition of $H(P)$.
Each wire and gate adds boundedly many labels, triangles, sums and
comparisons. All tests are specified before seeing an alphabet.

\begin{proposition}\label{prop:converse}
If $H(P)$ has a code with at most $q^3$ values for $q$-letter messages,
then $v_p(q)\in D_p(P)$ for every prime $p$ dividing $q$.
\end{proposition}
\begin{proof}
We obtained endomorphisms of an abelian group $K$ of order $q$
satisfying $P$. For a fixed prime $p$ split off the kernel of
multiplication by $p$ and continue on its image. Both subgroups are
invariant under every endomorphism, so the restrictions preserve
identity and every equation. The orders multiply to the original
order. Whenever $p$ divides the current order, Cauchy's theorem gives
a nontrivial kernel, so the iteration terminates at order prime to $p$.
The kernels are vector spaces over $\Fp$. Their direct sum carries
a solution and has dimension $v_p(q)$, as also follows from the
primary-factor argument in \cite[Lemma~2.2]{Ganz}.
\end{proof}

\section{Constructing broadcasts}\label{sec:construct}

Fix a finite abelian group $K$ of order $q$ as message alphabet.
We first give a sufficient condition for a broadcast in $K^3\times R$,
where $R$ is an abelian group of order $r$. A map has \emph{small
error} if its image lies in a subgroup of $K$ of size at most $r$.
The subgroup may be different for every equation. We include the
trivial $R$.

\begin{lemma}\label{lem:forward}
Assign automorphisms to the two unit labels of each wire.
Take their difference as the wire value and evaluate all unit
products exactly. Suppose that
\begin{enumerate}
\item the residual at the prescribed identity and at every gate
      has small error, and
\item for the starting slopes $a,b$ of every comparison sequence,
      there are automorphisms $E,F$ such that
      $I-baE^{-1}F^{-1}EF$ has small error.
\end{enumerate}
Then $H(P)$ admits a broadcast using $q^3r$ values.
\end{lemma}
\begin{proof}
Put the outputs in their respective coordinates of $K^3$.
Add the ordinary inputs by their incident contributions, leaving the
last coordinate zero. For each unit label use slope equal to that
label on each of the three sides, oriented from smaller to larger
site, and give the copy the same contributions. The edge signs here
are in the original coordinates, before the group identifications of
Section~\ref{sec:recover}. For each cycle \eqref{eq:cycle} set
$L_1=0$, take $R_j=P_j-L_j$, and for $j<3$ take $L_{j+1}=Q_j-R_j$.
Only the last comparison can fail. Its discrepancy is up to sign the
gate residual. Use these maps as slopes on the ordinary edges.

For each test there is a homomorphism of the observed blocks onto
$K$ such that varying the hidden list contributes only to a small
subgroup. The homomorphism has coefficient $I$ on one observed
site. Here are all the choices.
\begin{itemize}
\item For a double edge of slope $a$, apply $(u,v)\mapsto v+au$.
For a triangle of slopes $a,b,c$ in side order $12,23,13$, apply
$(u,v,w)\mapsto w+bv+cu$. The three edges are annihilated since
$c=ba$.
\item Use the assignments in Section~\ref{sec:six} for each comparison.
Test 1 there uses $w+bu+bc^{-1}v$. The two-site tests use the double
edge formula with the slope of the unit edge. Only the last
discrepancy in \eqref{eq:comm} may survive.
\item For a sum $A+B=C$ give $H$ contributions $(x,-Ax,-Bx)$.
The first two tests again use the two-site formula. The third uses
$w+v+Cu$, annihilating the edges $C,I_{23}$ and leaving
$(C-A-B)x$ from $H$.
\end{itemize}

For a test with small subgroup $N$, color each coset of $N$ injectively
by elements of $R$, reusing the colors between cosets. For the test
letter $z$, add $z$ at the site of coefficient $I$ and add its color
in the last coordinate. Do this for every test, adding all contributions.
The receiver knows the other tests, the unlisted ordinary inputs and
the observed output messages. After subtraction the homomorphism
identifies $z$ modulo $N$, and the color identifies it in the coset.
This explains why the extra alphabet is shared even for unrelated
error subgroups. When $K,R$ are vector spaces over $\Fp$, each
$N$ is a subspace. Extend a linear injection $N\to R$ to a linear map $K\to R$
by completing a basis. This gives the required coloring on
every coset and makes the encoder linear.

Each output receiver knows all inputs affecting its site. Each
ordinary receiver knows all other inputs and the output at its
designated site, where its own contribution is bijective. These
receivers can therefore decode as well.
\end{proof}

\subsection{Preserving the dimension}

We isolate the two pieces of linear algebra needed at a fixed width.
The first strengthens invertibility in the sum-of-units argument
\cite{Zelinsky}. For a related sum of two determinant-one matrices
see \cite[Theorem~4.3.2]{Karabulut}. We use a difference, including
in odd dimension.

\begin{lemma}\label{lem:units}
Every $d\times d$ matrix $X$ over a field, $d\ge2$, is $U-V$
with $\det U=\det V=1$.
\end{lemma}
\begin{proof}
Seek $X=UT$ with $\det U=\det(I-T)=1$ and set $V=U(I-T)$.
If $X$ is singular, choose a nilpotent $T$ with its kernel. A single
chain of length $\rk X+1$ and singleton zero blocks give the correct
nullity, and a basis change gives the kernel. The assignment
$Tx\mapsto Xx$ is an isomorphism of images. Extend it to an invertible
$U$, rescaling one complementary basis image to give determinant one.
Nilpotence gives the other determinant.

If $X$ is invertible, put $a=(-1)^d\det X$. Take a companion matrix
$T$ with characteristic polynomial $z^d-az+a$. It has $\det T=\det X$
and $\det(I-T)=1$, so $U=XT^{-1}$ works.
\end{proof}

\begin{lemma}\label{lem:repair}
Let $a,b\in\SL_d(\Fp)$, $d\ge2$. There are $E,F\in\GL_d(\Fp)$ with
\[
             \rk(I-baE^{-1}F^{-1}EF)\le1.
\]
The rank can be zero unless $d=p=2$.
\end{lemma}
\begin{proof}
Apply Thompson's theorem \cite{Thompson,ThompsonAMS} to $(ba)^{-1}$.
For finite fields the only possible exception for commutators of
\emph{general} linear matrices is $d=p=2$. In particular dimension two
over the field of three elements permits the general linear factors.
The exceptional group permutes its three nonzero vectors faithfully
and is $S_3$. The identity and both three-cycles are commutators.
A transposition fixes a nonzero vector, so choosing $E=F=I$ gives
rank at most one in that case.
\end{proof}

\begin{corollary}\label{cor:field}
On $K=\Fp^d$, an exact solution in dimension $d\ge2$ gives a code
for $H(P)$ with $p^{3d}$ values, except possibly when $d=p=2$. If there is an assignment with
identity exact and every gate residual of rank at most one, then
$p^{3d+1}$ values suffice for every $d\ge1$.
\end{corollary}
\begin{proof}
For $d\ge2$ apply Lemma~\ref{lem:units} at every wire. All unit
products and inverse orientations still have determinant one.
Lemma~\ref{lem:repair} therefore gives the corrections in
Lemma~\ref{lem:forward}, taking $r=1$ in the exact case and $r=p$
in the other. A rank-one image has $p$ elements. At $d=1$ and $r=p$,
the entire alphabet is a small subgroup. Any invertible unit choices
and identity corrections suffice.
\end{proof}

\subsection{Avoiding the matrix theorems}

For the qualitative spectrum we give a separate construction.
It allows a large change in width. Suppose the identity is exact
on a finite abelian group $V$ and each residual lies in a subgroup
of size at most $r$. On $H=V^2$ use
\[
        U_A(x,y)=(Ax+y,x),\qquad U_A^{-1}(x,y)=(y,x-Ay)
\]
as the two units for wire $A$. Their difference is $A\oplus A$.
Now work on $K=H^{\Aut(H)}$ with every unit repeated identically.
For any starting slopes $a,b$ coming from $H$, write $g=ba$ on $H$.
Let $(Ex)_i=i(x_i)$ and $(Fx)_i=x_{ig}$, where multiplication of
indices is composition. At coordinate $i$, $F^{-1}EF$ acts by
$ig^{-1}$. Thus $E^{-1}F^{-1}EF$ acts by $g^{-1}$ on every factor.

Write $L=2|\Aut(H)|$. The gate residuals are now repeated $L$ times
and have error subgroups of size at most $r^L$. Lemma~\ref{lem:forward}
therefore gives a broadcast with at most $|V|^{3L}r^L$ values for
messages of size $|V|^L$. In particular a positive exact dimension
$d$ over $\Fp$ gives attainment at width $dL$.

\section{Every width and every base}\label{sec:widths}

It remains to ensure that even when no exact solution exists the
broadcast misses the bound by at most one symbol. We adapt the
conjugation and shift argument of Ganz \cite[Lemma~8.1 and
Proposition~8.3]{Ganz}. We use a projection that alternates along
an odd cycle. An even width needs a second summand, with a different
exceptional equation.

\lead{The enlarged system.}
Keep every old gate. Denote the old identity wire by $D$ and give
$\widehat P$ a new identity wire $I$. Add
\begin{equation}\label{eq:guard}
 ST=TS=I,\qquad SX=X^2S,\qquad A^2=A,\qquad
 AX+XA=X,\qquad XB+D=I .
\end{equation}
For clarity these use eleven new wires
$I,S,T,X,A,B,AX,XA,X^2,SX,XB$. Use a common output wire for
$SX$ and $X^2S$. This gives eleven new gates.

\begin{lemma}\label{lem:guard}
On finite abelian groups the exact solutions of $\widehat P$
restrict to solutions of $P$, and every solution of $P$ extends.
For every prime $p$ and $d\ge1$, $\widehat P$ has an assignment on
$\Fp^d$ with the new identity exact and all gate residuals of rank
at most one.
\end{lemma}
\begin{proof}
The alternating equation gives $AX^2=X^2A$ on substituting
$AX=X-XA$ twice. Every endomorphism commuting with $X$ commutes
with $X^2$. These two finite centralizers have the same cardinality
by conjugacy, so $AX=XA$. Applying $A$ on the left in the alternating
equation and using $A^2=A$ gives $AXA=0$. Commutation gives $AX=0$
and hence $X=0$. This forces $D=I$. Conversely take $S=T=I$ and
$A=X=B=0$.

For the approximate assignment put all old wires equal to zero,
including $D$. Their homogeneous gate equations still hold. In odd
dimension $h=2m+1$ index positions cyclically from $0$ to $2m$.
Use
\[
    (Xv)_i=v_{i+1},\qquad B=X^{-1},\qquad
    (Sv)_i=v_{i/2},\qquad T=S^{-1}.
\]
Division by two takes place in the odd position cycle, regardless of
the characteristic. Take $A$ to keep even positions and zero the rest.
Then $(SXv)_i=v_{i/2+1}=(X^2Sv)_i$. All gates hold except possibly
$AX+XA=X$, with the residual supported at $2m$, including for $h=1$.

In even dimension take this assignment in dimension $d-1$ and append
one coordinate with $S=T=I$, $A=B=X=0$, all old wires still zero.
On the appended coordinate the only failing equation is $XB+D=I$.
Each gate thus has rank error at most one, although the two errors
are in different coordinates.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
Set $G_P=H(\widehat P)$. Proposition~\ref{prop:converse} followed by
Lemma~\ref{lem:guard} gives the necessary condition at every prime.
The construction with a change of dimension gives the reverse
implication for existence of a positive width.

For the qualitative rate proof alone, use the odd cycle on
$V=(\Z/b\Z)^h$. The only possible error lies in a group of size $b$.
The dimension-changing construction gives width $hL$ and length at
most $3hL+L$. Taking odd $h$ to infinity proves rate three, even
though $L$ may depend on $h$. The three outputs give the lower bound.

For the fixed-width assertions split a $q$-letter alphabet as a product
of alphabets of sizes $p^{v_p(q)}$. Apply Corollary~\ref{cor:field}
to each factor and transmit the outputs of those codes together.
Every receiver can decode component by component. In the exact case
all factors attain their bounds at the given dimensions. In general
Lemma~\ref{lem:guard} allows at most one extra factor $p$ for each
distinct prime, giving the last assertion.
\end{proof}

This proof isolates the role of the machine in Theorem~\ref{th:main}.
For any system having no exact dimensions one or two at any prime,
the same reasoning determines the precise successful widths from its
dimension sets, whether or not they are tails.

\section{Few missing messages}\label{sec:sparse}

The graph above has bounded lists at test receivers, but an output
may be missing many inputs and an input may be missing at many
receivers. We treat the two problems separately. Compare the linear
occurrence construction of \cite[Sections~12.1--12.2]{Ganz}, with
bounds three and seven. Here the reverse direction must work for an
arbitrary function.

\subsection{At most three interferers per receiver}

Let the three output receivers know all inputs. For each ordinary
input $e$ and each site $i$ outside its incidence set, add a test
listing only $e$ and observing just $i$. All other receivers know this
new test. Its interferers are $e$ and the other two outputs.

At equality, with the other inputs fixed, the test letters require
$q$ disjoint nonempty subsets of the $q$ possible values at $i$ in
one fiber. Each subset is a singleton. Thus changing $e$ alone does
not affect site $i$. Varying absent inputs one at a time restores
the required dependence of each output. Fix the new tests at base
letters and the entire converse for $H(\widehat P)$ applies. For
the upper bounds simply add each new letter at its observed site.
The missing input contributes zero there. Other receivers subtract
the known additions. Each previous test listing $D$ and observing
$J$ has $|D|\le|J|$, so now no receiver has more than three interferers.

\subsection{At most four uses of each interferer}

Let $G_0$ be the graph just obtained. Each message $j$ used as an
interferer lies in an acyclic triple $\{j,a_j,b_j\}$. For an output
use the three outputs. For an ordinary input use the two outputs
unknown to its receiver. Test messages never interfere. In particular,
fixing the other effective coordinates, any encoder on $G_0$ is
jointly injective in the three coordinates of such a triple.

Order the $d_j$ uses of $j$ as an interferer. Write $L_{j,0}=j$.
For use $r=1,\ldots,d_j$ introduce new messages $C_{j,r},L_{j,r}$
whose own receivers know all other messages. At the old receiver
replace this occurrence of $j$ in its interference list by $C_{j,r}$.
Add three more messages $F,U,V$ private to the link. With $L=L_{j,r-1}$,
$C=C_{j,r}$ and $R=L_{j,r}$, set
\[
                  D_F=\{L,C,R\},\qquad
                  D_U=\{F,L,C\},\qquad D_V=\{F,C,R\}.
\]
Here $D_i$ is the whole set of interferers at $i$. This specifies all
side information. An internal $L$ occurs twice per adjacent link, $C$
occurs three times here and once at an old receiver, and $F$ occurs
twice. There are five extra messages per missing arc, so the size
remains linear. The messages $U,F,C$ form an acyclic triple.

\lead{Extending a code at any length.}
Label the alphabet by an abelian group, using vector addition for a
linear code. Run the original encoder on
effective coordinates, initially equal to the original messages.
For every link of $j$, add $C_{j,r}+L_{j,r}$ to coordinate $j$,
$F$ to coordinate $a_j$, and $U+V$ to coordinate $b_j$. Sum all
these additions before encoding.

An old receiver can compute every effective coordinate in its old
side information. The only unknown additions are to its old
interferers. It decodes its effective demand and subtracts the known
additions. A copy receiver knows all other letters, so its letter
is determined by injectivity in the one affected coordinate. At any
of $F,U,V$ only coordinates $j,a_j,b_j$ can be uncertain, so joint
injectivity recovers all three. The receiver at $F$ can read its
letter from the second, and at $U$ or $V$ from the third after
subtracting known terms.

\lead{Restricting a code at equality.}
Fix everything except $U,F,L,C$ on one link. At each pair of values
of $U,F$, varying $L,C$ gives a set of broadcasts. The $q^2$ sets
are disjoint since $U$ decodes first and then $F$ can decode.
Each has at least $q$ values by varying $L$ alone. At the bound $q^3$
each therefore has exactly $q$ values. Varying $L$ alone or $C$
alone exhausts the same set, at every assignment. Using $V,F,C,R$
gives the same statement for $C$ and $R$. By transitivity it holds
for all copies of $j$, including $j$ itself.

Restrict the encoder by fixing every new message. Suppose two old
assignments agree on receiver $i$'s old side information and give
the same restricted broadcast. In the second assignment change each
old interferer to agree with the first assignment. After each change,
adjust the corresponding occurrence copy at receiver $i$ to restore
the previous broadcast. Indeed, in the updated context varying the
original would allow a return to that value, so varying its copy will
also allow it. These adjusted copies are exactly the messages unknown
to the new receiver at $i$ apart from its demand. All its side
information now agrees, while its demand has been left untouched.
Decoding forces the original demands to agree. This verifies the
restricted encoder on $G_0$.

The two directions preserve the upper bound and the exact yes-or-no
test at length $3t$. This proves the asserted sparsity in
Theorem~\ref{th:main}.

\lead{Sharpness of three.}
If every receiver has at most two interferers, take a sufficiently
large extension of any prime field. Give the messages distinct field
elements $x_i$ and broadcast their linear combination with columns
$(1,x_i,x_i^2)^\top$. Any at most three columns are independent.
Every receiver recovers its demand after cancelling known terms.
For a graph of rate three this supplies finite attainment at every
prime. The same conclusion holds when each message appears as an
interferer at most twice. Apply the argument to the reversed graph.
For each vertex there is an extracting row with nonzero pairing
against its column and zero pairing against all its interferers.
Interchanging rows and columns gives the required pairings for the
original graph. Thus the best universal bound on uses, with three
interferers per receiver, lies between three and four.

\section{From enumerators to all larger dimensions}\label{sec:program}

Two tasks remain in the deduction of Theorem~\ref{th:main}. We
must detect a halting computation in a nonzero matrix space and turn
one admissible dimension into a whole tail. Separating the tasks lets
us use the shortest period of a vector over the prime field, without
an eigenvalue analysis. We use the clock, multiplicative registers,
characteristic test and paired forward maps of
Ganz \cite[Sections~9--10]{Ganz}. The model constructed below can
be much larger than the model there.

\begin{lemma}\label{lem:machine}
From an enumerator for $S$ one can produce a finite system $P$ with
$D_p(P)\ne\varnothing$ if and only if $p\in S$.
\end{lemma}

\begin{proof}
At time $t$ a finite control sees the table of equalities among
its registers and the constant zero, and the bit $[p\mid t+1]$.
Each register starts at zero. A step simultaneously copies into each
register an old value or zero, optionally incremented by one, and
changes state. The registers therefore lie in $[0,t]$ at time $t$.

Count up to the first positive multiple of $p$, saving that count.
Now try witnesses $y=0,1,\dots$ to the enumerator printing $p$ within
$y$ steps. Bounded simulation is primitive recursive, and the register
instructions suffice for every primitive recursive test. Indeed,
projections, zero and successor take one step. For composition run the
inner programs on separate registers, letting each wait when done,
then load the outer program. For primitive recursion compute the base
once and keep the parameters, a counter and an accumulator. While the
counter differs from the argument, load the step program with these
values, replace the accumulator by its output and advance the counter.
Scratch registers can be cleared at every load. Make the halt absorbing.

\lead{Equations for this control.}
Use a matrix $U$ with a left inverse, a clock $C$, a counter $A$,
one $Z_i$ per register and one $P_s$ per state. Write $Z_*=I$ for
the constant zero. For $d=0,1$ introduce $J_d,K_d$ and require
\[
 \sum_d K_dJ_d=I,\qquad UJ_d=J_dU,\qquad
 P_{\rm start}J_d=CJ_d=Z_iJ_d=J_d,\qquad AJ_d=0.
\]
For each nonhalting state $s$, each possible table of answers including
the bit, and each of two labels, introduce a pair $L,R$. With $s'$
the destination, $r_i$ the source for register $i$ and $b_i$ its
increment, require
\[
 \begin{aligned}
 \sum_{\text{tables, labels}} RLP_s&=P_s, &
 P_{s'}L&=L, & UL&=LU,\\
 CL&=LUC, & AL&=L(A+I), & Z_iL&=LU^{b_i}Z_{r_i}.
 \end{aligned}
\]
The sum is taken separately at each $s$. Also impose $L=E(C-I)L$.
For each comparison let $B=Z_i-Z_j$, and for the bit put $B=A+I$.
A yes answer requires $LB=0$, a no answer $L=HB$. Use fresh $E,H$
for their respective equations. These lists are finite, and moving
negative summands to the other side gives ordinary wire equations.

\lead{The shortest return.}
In a nonzero model $U$ permutes the nonzero vectors. Let $h$ be
the shortest positive period among them. Take a vector of this
period and apply a $J_d$ with nonzero result. There is such a choice
by the first sum. This starts the following invariant with the true
state $s$ and register contents $m_i$ at time $t$,
\[
 x\ne0,\qquad U^h x=x,\qquad P_sx=x,\qquad Cx=U^t x,
 \qquad Ax=tx,\qquad Z_ix=U^{m_i}x.
\]
At a nonhalting state and $t<h$, the second sum gives a $y=Lx\ne0$.
An asserted equality requires $U^{m_i}y=U^{m_j}y$. Unequal exponents
in $[0,t]$ would give a shorter positive period. An asserted
inequality between equal values would force $Lx=0$. Similarly an
affirmative bit requires $(t+1)y=0$, and a negative bit is impossible
if $p\mid t+1$. Thus the table is correct. The equations propagate
the invariant to $y$ at time $t+1$. If $t+1=h$ then $Cy=y$ and
$y=E(C-I)y=0$, a contradiction. The program must halt before $h$.

\lead{Realizing a halt.}
Let $T$ be the first halt. In the extension of degree $T+2$ of $\Fp$
take a multiplicative generator $u$, whose order exceeds $T$.
Use coordinates $0\le i<2^{T+1}$ with times
\[
   t(0)=T,\qquad t(i)=T-\lfloor\log_2 i\rfloor\quad (i>0).
\]
On coordinate $i$ of time $t$, the matrices $U,C,A,Z_j$ act by
$u,u^t,t,u^{m_j(t)}$, respectively, and $P_s$ selects the coordinates
in state $s$.

For parity $d$ send coordinate $i$ of that parity to
$2^T+\lfloor i/2\rfloor$ under $J_d$ and kill the opposite parity.
The target is at time zero. For each nonhalting coordinate let the
$L$ with its state, true table and parity send $i$ to
$\lfloor i/2\rfloor$. The target has time $t+1$. Set all unused
columns to zero. Each of these partial maps is injective on its
chosen coordinates. Reverse it there for $K_d$ or $R$, extending
arbitrarily off its image. This proves both sum equations. The diagonal entries
give the other transition identities. For each used column take $E$
to multiply the target by $(u^{t+1}-1)^{-1}$ and, for each negative
answer, take $H$ to divide the column of $L$ by the corresponding
nonzero entry of $B$ at its source. Other entries are free wherever they are unused.
Here $1\le t+1\le T$ and unequal registers have distinct powers of
$u$. Restriction of scalars gives dimension $(T+2)2^{T+1}$.
\end{proof}

\begin{lemma}\label{lem:tails}
Given any $P$ one can construct $P^+$ with
$D_p(P^+)=\{d\ge1:\exists n\in D_p(P),\ 3n\le d\}$ at every prime.
\end{lemma}
\begin{proof}
Adapting the use of a corner in \cite[Sections~8--10]{Ganz},
retain the old gates and rename the old identity $D$. Give $P^+$
a new identity $I$. Impose $DX=X$ on all old wires, including $D$.
Using three pairs $A_i,B_i$ and two more wires $L,R$, impose
\[
 A_iD=A_i,\qquad B_iA_j=\delta_{ij}D,\qquad
 F=\sum_{i=1}^3 A_iB_i,\qquad F+LFR=I.
\]
The old wires give a solution on the image of $D$. If this image
were zero, every $A_i$ and hence $F$ would vanish. On three copies
of the image, $(x_i)\mapsto\sum_i A_ix_i$ is injective, since $B_j$
recovers $x_j$. Thus the image has dimension $n>0$ with $3n\le d$.

Conversely let $P$ act in dimension $n$ with $3n\le d$. By taking
$\lfloor d/(3n)\rfloor$ direct copies we may replace $n$ by their
combined dimension $m$, with $3m\le d\le6m$. On $V^3\oplus Z$,
$\dim V=m$, $\dim Z=d-3m$, put the old solution on the first copy
of $V$, zero elsewhere. Let $A_i$ move the first copy to copy $i$
and $B_i$ move it back, zero on other inputs. Then $F$ projects
onto $V^3$. Embed $Z$ into $V^3$ by $R$ and use a left inverse
into $Z$ for $L$, extending both by zero on the other summand.
This gives $LFR=I-F$.
\end{proof}

\lead{Alternative thresholds.}
If an explicit expression in terms of the halting time is desired,
one may instead feed the system of
\cite[Theorem~10.1 and (10.3)]{Ganz} directly into
Theorem~\ref{th:transfer}. Its finite threshold is a positive
integer factor times a sum of $T(p)+1$ positive integers. Including
the initial count takes at least $p$ steps, so the threshold is at
least three. This gives a second construction. We make no identification
between its thresholds and three times the least model dimension
in Lemma~\ref{lem:machine}.

\section{Forcing every gap and the last failure}\label{sec:progressions}

The padding in Lemma~\ref{lem:tails} deliberately forgets the spacing
between admissible dimensions. We now keep track of the dimension of
each time slice. A second run on a subspace removes a size restriction
in the construction of the first run.

\subsection{A dimension count with no slack}

Use the equations of Lemma~\ref{lem:machine}. Adjoin $Q,Y,D$ and
require
\begin{equation}\label{eq:extra}
 CU=UC,\qquad QJ_d=J_d,\qquad QL=L,\qquad QY=0,\qquad
 DYQP_s=QP_s.
\end{equation}
Use both $J_d$, all the forward maps $L$, and every halting state $s$
in the last equation. Only the last equation is restricted to halting
states.

\begin{lemma}\label{lem:divisor}
In a model on a nonzero $\Fp$-space $V$ the first halt $T$ exists.
With $a=2^{T+1}$, for some positive integer $m$,
\[
      \dim V=am,\qquad Q^2=Q,\qquad \rk Q=(a-1)m .
\]
Conversely, if the program first halts at $T$, such models exist
for every $m\ge T+2$.
\end{lemma}
\begin{proof}
Write $n=\dim V$. By the shortest-return argument in
Lemma~\ref{lem:machine}, the shortest positive period $h$ of a nonzero
vector under $U$ satisfies $T<h$. For $0\le t\le T$ let $s(t),m_i(t)$
be the true state and registers. Define $V_t$ by
\[
 Qx=P_{s(t)}x=x,\quad Cx=U^t x,\quad Ax=tx,\quad
 Z_i x=U^{m_i(t)}x\quad\text{for all }i.
\]
We impose no condition $U^h x=x$ here. Write $n_t=\dim V_t$.

The maps $J_0,J_1$ together inject $V$ into $V_0^2$ by the first sum
in Lemma~\ref{lem:machine}. At $t<T$, every map $L$ at state $s(t)$
for an incorrect table vanishes on $V_t$. Indeed, a false equality of
registers would require $U^i Lx=U^j Lx$ for different $i,j$ between
zero and $t$, impossible for $Lx\ne0$ by minimality of $h$. A false
inequality forces $Lx=0$ by the factorization through the difference.
The bit test works in the same way with $(t+1)I$ on $V_t$. The two
maps for the true table take $V_t$ into $V_{t+1}$ by the transition
identities and \eqref{eq:extra}. Together they are injective there
by the sum of $RLP_{s(t)}$. Hence
\[
           n\le 2n_0,\qquad n_t\le 2n_{t+1}\quad(t<T).
\]

The spaces $\ker(C-U^t)$ for $0\le t\le T$ form a direct sum.
Indeed, in a relation among their vectors apply $C-U^j$ to remove
the $j$th term. It preserves the other kernels by commutation, and on
the $i$th kernel it acts as $U^i-U^j$, injective by $|i-j|<h$ for
$i\ne j$. Induction on the number of terms proves the assertion.
Thus the $V_t$ form a direct sum fixed by $Q$. Also $Y$ injects $V_T$
into $\ker Q$, since $DYx=x$ there. Consequently
\[
 n\ \ge\ \sum_{t=0}^T n_t+n_T
       \ =\ 2n_0+\sum_{t=0}^{T-1}(2n_{t+1}-n_t)
       \ \ge\ 2n_0\ \ge\ n .
\]
All inequalities are equalities. In particular $n=2^{T+1}n_T$, and
$V$ is the sum of the $V_t$ and the extra copy $YV_T$. This identifies
$Q$ as the projection killing just that last summand.

Conversely use the coordinate construction in
Lemma~\ref{lem:machine} over the extension of degree $m$.
Its multiplicative generator still has order greater than $T$.
Let $Q$ keep all coordinates except zero, and set $Y=e_0 e_1^\top$
and $D=e_1 e_0^\top$ in the coordinate basis $(e_i)$. No starting or forward
map lands in coordinate zero. The only halting coordinates are zero and one,
and after $Q$ only one remains. This proves \eqref{eq:extra}.
Restrict scalars to $\Fp$.
\end{proof}

\subsection{Running the same equations on the image}

Keep this system, explicitly impose $Q^2=Q$ and introduce another
copy of the system on $\operatorname{im}Q$. To implement the copy
use a fresh variable $X'$ for each matrix variable $X$, substitute
$QX'Q$ for it and replace the identity by $Q$. Evaluating any term
gives its value on the image after applying $Q$ to the input, by
induction on sums and compositions. Conversely a solution on the image
can be extended by zero on $\ker Q$.

In a positive dimension $n=am$ the image has positive dimension
$(a-1)m$. Both copies use the same program and prime, hence the
same first halting time. The lemma forces $a\mid(a-1)m$, so $a\mid m$.
Conversely, for $n=a^2r$ with $r\ge1$ use the lemma with $m=ar$
and on the image with multiplicity $(a-1)r$. Both multiplicities
are at least $T+2$, since $T\ge p\ge2$ gives $2^{T+1}\ge T+3$.
Transport the inner model to the image by any linear isomorphism.
This proves that the positive dimensions are precisely the positive
members of $W_1(p)$, including the empty case when the program never
halts.

\subsection{Adding a width that works everywhere}

For the second graph we want the option of spending part of the
dimension in multiples of three. Take the system just obtained and a
system of matrix units
\[
   E_{ij}E_{kl}=\delta_{jk}E_{il},\qquad
   \sum_{i=1}^3 E_{ii}=I\qquad(1\le i,j,k,l\le3).
\]
The three diagonal images form a direct sum of equal dimensions,
using $E_{ij},E_{ji}$ as inverse maps between the corresponding
summands. Conversely the usual block units work in every multiple of
three.

Give the two systems separate identity wires $D_1,D_2$. Keep all
their gates, impose $D_iX=X$ on every wire in system $i$ including
$D_i$, and require $D_1+D_2=I$. These complementary projections split
the space into two images, each carrying the corresponding system
by restriction. Either image may be zero. Conversely take a direct
sum and extend every wire by zero on the other space. This proves the
dimension test $W_2(p)$.

\begin{proof}[Proof of Theorem~\ref{th:progressions}]
Every positive dimension in either test is at least three. Use
Theorem~\ref{th:transfer} and Section~\ref{sec:sparse} exactly as in
the threshold construction. For $G_1$ the test amounts to divisibility
of $t$ by
\[
   \mathop{\mathrm{lcm}}_{p\mid b}
        \frac{w_p}{\gcd(w_p,v_p(b))},
\]
where a zero factor gives zero and no positive width passes.
At a prime base each upper bound uses vector addition and the linear
coloring in Lemma~\ref{lem:forward}. The extra tests and the additions
to effective coordinates in Section~\ref{sec:sparse} preserve
linearity. The lower bounds already allow arbitrary functions.
\end{proof}

For $G_2$, at an admitted prime put $w=w_p$. Since $w\equiv1\bmod 3$,
the least elements of $W_2(p)$ in residues $0,1,2$ are $0,w,2w$.
Adding threes now gives every larger element in each residue.
The last failure is $2w-3$. For instance, with $w=64$ the last
failure is $125$, followed by $126$, $64+63$ and $64+64$. At any
prime the first success is three. The same width works in every base
because all exponents $3v_p(b)$ are multiples of three. It need not
be first at composite bases.

Finally take an enumerable undecidable set of primes, for example by
indexing primes with a halting set. On the second graph eventual
period one decides membership. On the first graph every gap at an
admitted prime is $w_p$. If a total computable function bounded either
this gap or the last failure on the second graph for all sufficiently
large admitted primes, it would also bound $T(p)$ there, since
$T(p)<w_p\le2w_p-3$. Simulate
that many steps, handling the finitely many smaller primes by a fixed
table. This would decide membership, a contradiction.

\section{Prescribing a first width and all eventual divisors}\label{sec:profiles}

\lead{A necessary test from a pair of widths.}
Fix a prime base. The positive successful widths form an additive set
$A$, by concatenating broadcasts. This also holds for linear encoders.
If $A$ is empty its unique eventual divisor is zero, since every
positive integer has arbitrarily large multiples. Otherwise let $d$ be
the least positive difference between two members. Such differences
exist since $x\in A$ implies $2x\in A$. Take $x,x+d\in A$.
For $y\in A$ write $y=qd+r$ with $0\le r<d$. The two members
\[
                    (q+1)x+y,\qquad x+q(x+d)
\]
differ by $r$, so $r=0$. Conversely $x/d$ and $x/d+1$ generate
all sufficiently large integers by addition. Indeed, writing an
integer $u=q' (x/d)+r'$ with $0\le r'<x/d$, for large $u$ we have
$q'\ge r'$ and may use $r'$ copies of $x/d+1$ and $q'-r'$ of $x/d$.
Thus $A$ consists eventually of all multiples of $d$.

For $j>0$ we have
\[
      d\mid j \quad\Longleftrightarrow\quad
      \text{some } t\ge1 \text{ satisfies } t,t+j\in A.
\]
The forward implication uses sufficiently large multiples and the
reverse uses divisibility of every success. This includes the empty
case. Any purported positive eventual divisor must divide every
success, by comparing two large consecutive multiples of that
success. Hence it satisfies the same equivalence and is unique.

At given $p,t$ the finite test for a code can be run in either model.
For linear encoders enumerate matrices and test the same separation
of demands with side information fixed. Searching for a witnessing
pair therefore gives exactly the enumerability condition in
Theorem~\ref{th:first}. The other necessary condition follows from
success at $a$ alone.

\lead{A lower cutoff for dimensions.}
For a matrix system $B$, one can replace its positive dimension
set at each prime by the upward closure of that set. Keep the gates,
rename the identity $D_0$, require $D_0 X=X$ for every old wire,
including $D_0$ itself,
and add $D_0+LD_0R=I$. The image of $D_0$ carries the old system
and is nonzero in positive dimension. Conversely, given a solution
in dimension $d$, use $\lfloor n/d\rfloor$ copies in dimension
$n\ge d$, extending by zero. The remaining space is smaller than
$d$, so embed it into the active part by $R$ and return it by $L$
as in Lemma~\ref{lem:tails}. In particular, applying this operation
to matrix units of order $a$ tests precisely $n\ge a$ in positive
dimension.

\begin{proof}[Sufficiency in Theorem~\ref{th:first}]
For $a=1$ the conditions force $D(p)=1$ everywhere. Three
messages with no side information give the conclusion. Suppose now
that $a\ge2$. For $1\le j\le a$ choose an enumerator for the test set
$\{p:D(p)\mid j\}$. This is a finite list, with no uniformity
assumption on the tests. For each $j$ make one system requiring
both matrix units of order $j$ and the simulation of that enumerator
from Lemma~\ref{lem:machine} with the upward closure just described.
Impose both on the whole space with the same identity and otherwise
independent wires. At a prime passing the test this system allows all
sufficiently large multiples of $j$ and only multiples of $j$. At a
prime failing the test it allows no positive dimension. The two
systems need only act on spaces of the same dimension, since a
change of basis identifies each one with the standard space.

Combine the systems by repeated addition of dimension sets as in
Section~\ref{sec:progressions}, allowing zero summands. Add also
the unconditional system of matrix units of order $a$. Every
resulting dimension is divisible by $D(p)$, dimension $a$ is
available, and the branch $j=D(p)$ supplies every sufficiently
large multiple of $D(p)$. Here $1\le D(p)\le a$ by the first
condition. Finally impose the lower cutoff $n\ge a$ on the whole
system. This preserves those conclusions and rules out every
positive dimension below $a$.

\lead{The exceptional plane.}
If $a\ge3$, use the transfer and sparse transformation as in
Theorem~\ref{th:progressions}. For $a=2$ there is one difficulty.
The exception in Lemma~\ref{lem:repair} allows a discrepancy in
dimension two over $\mathbb F_2$, whereas we need exact equality.

Only in this case $a=2$, add one more optional summand to the
dimension set. It is added after the lower cutoff, which acts on the old
summand alone. The new summand uses the equations
\[
              I+I=0,\qquad X^2+X=I
\]
with $I$ the identity of that summand. Any positive dimension for this system is in
characteristic two. There $X^3=I$ and $X$ fixes no nonzero vector.
The nonzero vectors therefore split into triples, so the dimension
$d$ is even since $3\mid 2^d-1$. Adding this summand preserves the set of
positive dimensions. All even dimensions were already available,
and solutions are closed under direct sum.

At width two over the binary field take just this new summand on
$\mathbb F_4$, with $X$ multiplication by a generator of its group
of units. Set the old summand to zero. Every wire, including those
introduced to implement sums and products, acts by multiplication
by a scalar of $\mathbb F_4$. This stays true with the exact guard
in Lemma~\ref{lem:guard}. Write each scalar as a difference of two
nonzero scalars, possible by avoiding at most two values. Thus all
starting slopes in Lemma~\ref{lem:forward} are scalar maps.
For starting slopes $u,v$ put $r=(vu)^{-1}$ and let $s$ be the
binary-linear Frobenius
involution $x\mapsto x^2$. Then $s^{-1}rs=r^2$, so $[r,s]=r$.
This repairs every comparison exactly without assuming that all
binary plane automorphisms are commutators.

At odd primes in dimension two Lemmas~\ref{lem:units} and
\ref{lem:repair} already give exact codes. Higher dimensions and
the one-symbol bound use the usual transfer. This proves the desired
dimension test in all cases, since the converse never needed a
lower cutoff of three. As in Theorem~\ref{th:progressions} the
prime-field encoders are linear. At width $a$ each prime exponent
is a multiple of $a$, so this width works over every base.
\end{proof}

\lead{Bounded divisors without a prescribed first width.}
For any bounded function $D$ on the primes, even allowing $D(p)=0$,
the second condition alone characterizes the possible eventual
divisors. Use branches up to any positive upper bound, omit the
unconditional branch and take the final cutoff to be three.
At a prime with $D(p)=0$ every test fails. At all other primes
the $j=D(p)$ branch still supplies the required tail.
Both this construction and the one in Theorem~\ref{th:first} have
eventual divisor at each fixed base $b$ given by
\[
       \mathop{\mathrm{lcm}}_{p\mid b}
         \frac{D(p)}{\gcd(D(p),v_p(b))}.
\]
Divisibility is necessary at every success. For sufficiency on the
tail take $t$ large enough for the finitely many local dimension
tests at $t v_p(b)$. This threshold can depend on $b$.

\section{Undirected side information}\label{sec:undirected}

We now pass from the directed graphs above to undirected ones. The
construction comes from \cite[Proposition~10]{Threshold}, where the
first assertion below is stated for limiting rates and the second for
one multiplier $m$. We recall the graph and prove the two assertions
in the form needed for a single code.

\begin{proposition}\label{prop:undirected}
From a nonempty directed graph $G$ one can effectively construct an
undirected graph $R$ with at most four interferers at every receiver
and three vertices no two of which know each other's words, such that
the following hold.
\begin{enumerate}
\item If $R$ has a code with $q$-letter messages and at most $q^3$
      broadcast values, then so does $G$, for the same $q$. If the
      first encoder is linear over a field, so is the second.
\item If $G$ has a linear code over a field $F$ of width $s$ and length
      $3s+h$ with $h\ge0$, then for every sufficiently large $m$
      there is a linear code for $R$ over $F$ of width $ms$ and
      length $m(3s+3h)$.
\end{enumerate}
\end{proposition}

\lead{The graph.}
We list the pairs that do not know each other's words, and call
them edges. First form $R_0$. Keep the vertices of $G$ with no edges
among them. For each receiver $B$ of $G$, with interferers $J$, add
eleven vertices $U,V,C$ and $X_j,O_j,Y_j,Z_j$ for $j=1,2$, and the
following edges.
\begin{itemize}
\item Join $U$ to every vertex of $J$ and to $C,O_1,O_2$. Join $V$ to
      $B,C,X_1,X_2$, and join $B$ to $C$.
\item For $j=1,2$ make $X_j,O_j,Z_j$ a triangle and join $Z_j$ to
      $Y_j$. Make $Y_1,Y_2,C$ a triangle.
\end{itemize}
Next replace a vertex of degree $e$ in $R_0$ by a cycle of $e+1$
positions, one for each of its edges and one spare. At position $k$ put
four vertices $M_k,L_k,P_k,Q_k$. Join $P_k$ and $Q_k$ to each other
and to each of $M_k,M_{k+1},L_k$, with cyclic indices. Replace an edge
of $R_0$ by an edge between the two vertices $L$ at its positions.
There are no other edges. Every degree in $R$ is at most four, and
$L_k,P_k,Q_k$ is a triangle.

\begin{proof}[Proof of the first assertion]
We may take $q>1$. Give a code for $R$ independent uniform messages
$X_v$ and let $W$ be the broadcast. For a set $A$ of vertices put
\[
        g(A)=\frac{H(W\mid X_v,\ v\notin A)}{\log q}.
\]
Since $W$ is a function of all the messages, $g(A)$ is
$H(W,X_{A^c})/\log q-|A^c|$. Hence $g$ is submodular. It is increasing,
$g(\varnothing)=0$, and the total is at most three. If $A$ consists of
interferers of $i$, then $W$ and the messages outside $A\cup\{i\}$
determine $X_i$, so
\begin{equation}\label{eq:unit}
                     g(A\cup\{i\})=g(A)+1 .
\end{equation}
Thus an edge has rank two and a triangle has rank three. The set $N(i)$
of all interferers of $i$ has rank at most two. Say that $A$
\emph{spans} $v$ if $g(A\cup\{v\})=g(A)$. By submodularity a larger
set spans at least as much, and adding all spanned vertices leaves the
rank unchanged.

Consider one position $k$. The set $A=\{M_k,M_{k+1},L_k\}$ consists of
interferers of $Q_k$, and $A\cup\{Q_k\}=N(P_k)$. By \eqref{eq:unit}
$g(A)+1\le2$, so $A$ has rank one and each of its members spans the
others. The three sets $N(M_k),N(M_{k+1}),N(L_k)$ contain the edge
$P_kQ_k$ and have rank at most two. They all have the same span as
that edge. Going around the cycle, all vertices $M_k,L_k$ belonging to
one vertex $v$ of $R_0$ span one another, and their sets of
interferers have a common span. Let $\hat v$ be one of the vertices
$M_k$ for $v$. For an edge $vw$ of $R_0$ the span of $N(\hat v)$ then
contains a vertex $L$ belonging to $w$, and so it contains $\hat w$.

For sets of vertices of $R_0$ write $g_0(A)=g(\{\hat v:v\in A\})$.
If $A$ consists of interferers of $v$ in $R_0$, the span of $N(\hat v)$
contains all $\hat w$ with $w\in A$. By submodularity and
\eqref{eq:unit} at $\hat v$, the increment
$g_0(A\cup\{v\})-g_0(A)$ is at least one, and it is at most
$g(\{\hat v\})=1$. So \eqref{eq:unit} holds for $g_0$ on $R_0$, and
again edges have rank two, triangles have rank three, and a set of all
interferers of one vertex has rank at most two.

Take a receiver $B$ of $G$ with interferers $J$. The interferers of $V$
have rank at most two and include the edge $BC$, so $B,C$ span
$X_1,X_2$. In the same way the interferers of $Z_j$ show that
$X_j,O_j$ span $Y_j$. Hence $J\cup\{C,O_1,O_2\}$ together with $B$ spans
the triangle $Y_1Y_2C$ and has rank three. Without $B$ this is the set
of interferers of $U$, of rank at most two. So $B$ adds at least one
to its rank, and at least one to the rank of the subset $J$.

Put $A=\{\hat v:v\in J\cup\{B\}\}$. The last inequality says that, given
the messages outside $A$, the broadcast and $X_{\hat B}$ have mutual
information at least $\log q=H(X_{\hat B})$. Therefore $W$ and the
messages outside $A$ determine $X_{\hat B}$ on every input. Now fix every
message of $R$ outside $\{\hat v:v\in G\}$ at one letter, taking zero if
the encoder is linear. The restricted encoder meets every demand of $G$.
It uses no new values and stays linear.
\end{proof}

\begin{proof}[Proof of the second assertion]
The proof of \cite[Proposition~10]{Threshold} writes down column and row
spaces for the vertices of $R_0$ in terms of a linear isomorphism from
the enlarged broadcast space to its dual, together with one scalar for
each receiver of $G$. These must avoid the zeros of finitely many
polynomials, none of them zero. For a given code the sum of their
degrees is a fixed number. Every extension of $F$ with more elements
than this sum permits the choices. If $F$ is infinite, choose in $F$
itself and repeat the code $m$ times. If $F$ is finite, restriction of
scalars from the extension of degree $m$ gives width $ms$ and length
$m(3s+3h)$ over $F$. The passage from $R_0$ to $R$ in the same proof changes neither
the field nor the width nor the length.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:undirected}]
Let $G$ be one of the directed graphs and $R$ the graph from
Proposition~\ref{prop:undirected}. The codes constructed for $G$ over a
prime field are linear. So $G$ has linear codes of length $3s+1$ at all
widths $s$, and at a large width $t$ it has a linear code of length $3t$
exactly when $D(p)\mid t$.

The triangle gives the lower bound $3t$ on the length at width $t$.
Take $h=1$ and $p=2$ in the second assertion. The lengths divided by the
widths are at most $3+3/s$, and $s$ is arbitrary. So the rate is three
in base two, and by Section~1 the limiting cost does not depend on the
base. In an
undirected graph an induced acyclic set has no two vertices that know
each other's words. Four such vertices would force rate four, so the
largest such set is a triangle.

Fix a prime $p$. By Section~\ref{sec:profiles} every successful width
is a multiple of the eventual divisor and all large multiples succeed.
So the eventual divisor is the greatest common divisor of the
successful widths, or zero if there are none. By the first assertion
every success for $R$ is a success for $G$. If $D(p)=0$ there are none.
Otherwise write $d=D(p)$ and choose $n$ such that the widths $dn$ and
$d(n+1)$ succeed for linear codes on $G$. By the second assertion, for
large $m$ the widths
\[
     dnm,\qquad dn(m+1),\qquad d(n+1)m,\qquad d(n+1)(m+1)
\]
succeed for linear codes on $R$. The first two have greatest common
divisor $dn$ and the last two $d(n+1)$, so all four have $d$. Every
success for $R$ is a multiple of $d$. Hence $d$ is the eventual divisor
of $R$, for linear and for arbitrary encoders.

For the graph of Theorem~\ref{th:main} the eventual divisor is one on
$S$ and zero elsewhere, which gives the last assertion.
\end{proof}

The multiplier $m$ depends on the code, so this argument says nothing
about the first successful width of $R$. For $G_1$ in
Theorem~\ref{th:progressions} and undecidable $S$ the divisors $w_p$ exceed
every computable bound at arbitrarily large primes of $S$. The same is
therefore true of an undirected graph with at most four interferers at
each receiver.

\section{Fields of every characteristic}\label{sec:characteristics}

Fix a graph, a width $t$ and a length $l$. For a linear encoder over a
field $K$ let the $l\times t$ matrix $E_i$ carry the word of vertex $i$.
Receiver $i$ can decode exactly when there is a $t\times l$ matrix $D_i$
with
\begin{equation}\label{eq:linear}
   D_iE_i=I,\qquad D_iE_j=0\quad\text{for every interferer }j\text{ at }i.
\end{equation}
Indeed, decoding means that $E_ix+\sum_jE_jy_j=0$ forces $x=0$, where
$j$ runs over the interferers. Then
$E_ix+\sum_jE_jy_j\mapsto x$ is a well-defined linear map, which
extends to $K^l$. Together \eqref{eq:linear} is a finite system of
polynomial equations with integer coefficients in the entries of all
these matrices.

\begin{lemma}\label{lem:fields}
For a fixed graph and fixed $t,l$ the following hold.
\begin{enumerate}
\item A solution of \eqref{eq:linear} over a field $K$ gives a linear code
      of width $mt$ and length $ml$ over the prime field of $K$, for some
      $m\ge1$.
\item A solution over $\mathbb Q$ gives one over $\Fp$ for all but finitely
      many primes $p$.
\item Solutions over $\Fp$ for infinitely many $p$ give one over some
      finite extension of $\mathbb Q$.
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion the equations generate a proper ideal over the
prime field, so they have a solution in its algebraic closure. The
entries lie in an extension of some finite degree $m$. Restrict scalars.
For the second, reduce modulo any prime that divides no denominator.
For the third, suppose there is no solution over the algebraic closure
of $\mathbb Q$. Then $1$ is a combination of the equations with
polynomial coefficients over $\mathbb Q$. Clearing denominators, a
nonzero integer $N$ is such a combination over $\mathbb Z$. There can
then be a solution over $\Fp$ only if $p\mid N$.
\end{proof}

By the first assertion and extension of scalars, whether a graph has
$K$-linear codes of length $3t$ at some width $t$ depends only on the
characteristic of $K$. Now fix the width too and ask in which
characteristics some field has a code. Reduction modulo the primes of a
number field and the argument for the third assertion leave only two
possibilities, a finite set of primes, or zero and all but finitely many
primes.

\begin{proof}[Proof of Theorem~\ref{th:characteristics}]
Suppose that a graph realizes $C$. A prime $p$ is in $C$ exactly when
some width has a linear code of length $3t$ over $\Fp$. A search over
widths and matrices enumerates these primes. If $0\in C$ there is such a
code over $\mathbb Q$ at some width, and by Lemma~\ref{lem:fields}
there is one at the same width over all but finitely many $\Fp$. Both
conditions are necessary.

Conversely let $S$ be the set of primes in $C$. We choose a directed
graph $G$ and let $R$ be the graph of
Proposition~\ref{prop:undirected}.

\lead{Zero is not in $C$.}
Take $G=G_1$ from Theorem~\ref{th:progressions}. By
Theorem~\ref{th:undirected} the eventual divisor of $R$ at $p$ is $w_p$,
so $R$ has a code of length $3t$ over $\Fp$ at some width exactly for
$p\in S$. Suppose there were one in characteristic zero. By
Lemma~\ref{lem:fields} some width $t$ would succeed at all but finitely
many primes $p$. At each of them $w_p$ is positive and divides $t$. But
$w_p>p$, a contradiction for $p>t$.

\lead{Zero is in $C$.}
Let $N$ be the product of the finitely many primes outside $C$. Let $P$
be the matrix system for $NX=I$, using $N-1$ additions. It has a
solution in dimension $d$ over $\Fp$ exactly when $p\nmid N$, for each
$d\ge1$. Let $G$ be the graph from Theorem~\ref{th:transfer}. At primes
$p\nmid N$ the second part of that theorem gives a linear code of width
three and length nine over $\Fp$.
By Lemma~\ref{lem:fields} it has a linear code over $\mathbb Q$ of width
$3k$ and length $9k$ for some $k$. The second assertion of
Proposition~\ref{prop:undirected} with $h=0$ passes these codes to $R$.
At a prime $p\mid N$ a code for $R$ with $q=p^t$ and at most $q^3$ values
would give one for $G$ and then a solution of $P$ over $\Fp$, which does
not exist.

\lead{The rate.}
The upper bounds in Theorem~\ref{th:transfer} come from linear codes at
prime bases, as noted in the proof of Theorem~\ref{th:progressions}. So
in both cases $G$ has linear codes of width $s$ and length $3s+1$ over
every $\Fp$ and for every $s$. The proof of Theorem~\ref{th:undirected}
used only this to show that $R$ has rate three for arbitrary codes and
that its largest induced acyclic set is a triangle. The triangle gives
length at least $3t$ over every field. In characteristic $p$ the second
assertion of Proposition~\ref{prop:undirected} gives codes for $R$ with
ratio $3+3/s$. In characteristic zero Lemma~\ref{lem:fields} first gives
a code for $G$ over $\mathbb Q$ of width $ks$ and length $k(3s+1)$ for
some $k$. The same assertion with $h=k$ again gives ratio $3+3/s$. Since
$s$ is arbitrary the rate is three over every field.

\lead{Integer bases.}
A code for $R$ of length $3t$ in base $b$ gives one for $G$. By
Theorem~\ref{th:progressions} or Theorem~\ref{th:transfer} every prime
divisor of $b$ is then in $S$. Conversely, if all prime divisors of $b$ are
in $S$ choose a width $t_p$ at which $R$ has a linear code of length
$3t_p$ over $\Fp$ for each of them, and let $t$ be the product of these
widths. Repeat the code over $\Fp$ to width $t\,v_p(b)$ and use the codes
for all $p\mid b$ together. This gives length $3t$ in base $b$.
\end{proof}

\section{Proof dependencies and verification}

The \href{https://github.com/joshnunley/index-coding-three/tree/v2.0.0}{companion}
proves Theorems~\ref{th:main}--\ref{th:characteristics} in Lean, with
Mathlib's \texttt{REPred} as the notion of computable enumerability.
The file \texttt{Statements.lean} states them using Mathlib and one page
of definitions. A code there has an encoder and one decoding function
for each receiver, a minimum length is the least element of a set of
natural numbers, the rate is the infimum of length over width, and an
acyclic set contains no directed cycle of side information. The
statements are \texttt{thresholds}, \texttt{progressions},
\texttt{consequences}, \texttt{first\_width},
\texttt{undirected\_bounded}, \texttt{undirected\_progressions} and
\texttt{characteristics} in the namespace \texttt{Article}. The two
undirected statements divide Theorem~\ref{th:undirected} according to
whether the divisors are bounded. All of them assert existence. That the graphs can be
computed from the enumerator is a written argument.

\lead{Changes from the first version.}
The \href{https://github.com/joshnunley/index-coding-three/tree/v1.0.0}{first companion}
proved the qualitative spectrum directly and stated the exact lengths
conditional on two facts about matrices, collected in
\texttt{FieldInput}. Both are now proved, and the lengths need only the
enumerability hypothesis. Theorems~\ref{th:progressions},
\ref{th:first}, \ref{th:undirected} and~\ref{th:characteristics} are new.

\lead{Which commutator argument is checked?}
The proof above uses Thompson's theorem to obtain a single commutator
in Lemma~\ref{lem:repair}. Lean uses the second choice in
Section~\ref{sec:six}. It proves the determinant-one difference
lemma by reduction to a diagonal matrix, and proves directly that
two commutators suffice for determinant one in dimension at least
three. It handles dimension two with a rank-at-most-one error, and
dimension one by using the entire group for the spare letter.
This supplies the codes used in the threshold and progression theorems
without formalizing Thompson's theorem. The companion's
\texttt{ALGEBRA.md} describes the factorization.

At first width two, Lean uses the scalar binary model and the Frobenius
correction of Section~\ref{sec:profiles}. In odd characteristic
it proves exactness on a plane by factoring a nonscalar
determinant-one matrix into two unipotent maps. Each has the form
$I+N$ with $N^2=0$. The two equal factors $I+N/2$ have nilpotent
parts of equal rank, so the same conjugacy argument as in higher
dimension applies. The scalar case uses a cyclic shift.

\lead{Undirected graphs.}
Lean builds the undirected graph from the matrix system rather than from
$G$, and follows a longer chain of vertices. Its multiplier depends on
the graph alone, and it proves in addition that length $3t+1$ suffices
at every width in every base. For the graph $G_1$ there is a stronger
formal statement, \texttt{RateCut.Direct.direct\_exact}. It gives an
undirected graph with at most four interferers per receiver for which
the length formula of Theorem~\ref{th:progressions} holds at every width
and base, with $w_p$ replaced by $c\,w_p$ for a constant $c$ depending
only on the program. We do not give a written proof of that statement.

\lead{Other parts.}
Lean also checks the bounds for degree two in
Section~\ref{sec:sparse} and the finite-alphabet alignment argument
of Section~1. The asymptotic result at rate two is cited. The
effective compilation from descriptions, the linear graph size
estimate and the alternative thresholds using Ganz's theorem are
written arguments. No experimental calculation or external table is a
proof premise.

\lead{Contributions.}
Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to the mathematical arguments, literature review,
manuscript, Lean development and verification. Claude (Anthropic) wrote
Section~\ref{sec:undirected}, using the graph of \cite{Threshold}, and
Section~\ref{sec:characteristics}, whose theorem Codex had already proved
in Lean. Claude also wrote four of the 335 Lean modules,
\texttt{Statements}, \texttt{StatementsAudit},
\texttt{Flow.SymmetricTails} and \texttt{Flow.Characteristics}, which
build on the modules written by Codex. Model review is separate from human checking.

\clearpage
\begingroup
\small\raggedright

\endgroup

\end{document}